\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{164E62}
\usepackage{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[1]
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Prescribing spin-glass overlap laws on induced subgraphs of \unichar{8484}\unichar{179}},
pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, site overlap, ultrametricity, thermal fluctuations, site dilution}}
\title{\bfseries Prescribing spin-glass overlap laws\\ on induced subgraphs of \(\Z^3\)}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small January 2027\quad\href{https://doi.org/10.5281/zenodo.25875646}{\nolinkurl{https://doi.org/10.5281/zenodo.25875646}}}
\begin{document}
\maketitle

\begin{abstract}
We study site overlaps of independent replicas in the zero-field Edwards--Anderson model with independent standard Gaussian bonds and free boundaries. On connected induced subgraphs of the cubic lattice, adding arbitrarily sparse sets of sites can bring the thermal overlap array close to any weighted sum of independent replica sign products with nonnegative weights of total mass at most one. We count every site. For any prescribed accuracy, at every sufficiently low fixed positive temperature a finite list of additions works simultaneously for all targets with high probability over the bonds. The mean error per pair is controlled uniformly in the number of replicas. Along the selected sequences, every limit of the disorder-averaged laws has smooth densities in each finite set of off-diagonal coordinates. The same holds almost surely under every distributional limit of the random laws. Thus the absolute overlaps of three replicas are almost surely distinct in the limit. The thermal variance of the absolute overlap can be made arbitrarily close to \(1/4\). For any small \(\eta>0\) the two smallest absolute overlaps can differ by at least \(1/2-\eta\) with thermal probability at least \(3/8-\eta\). We control the weights by dividing large ordered blocks into groups and obtain smoothness from many smaller groups. One deterministic non-F{\o}lner exhaustion almost surely has a connected family of smooth subsequential overlap laws and also the point mass at the zero array.
\end{abstract}

\section{What can the overlap law look like?}\label{sec:intro}

Suppose two halves of a spin glass each have overlap close to \(1\) in absolute value. If the two signs agree, the full overlap still has large absolute value. If the halves choose their signs independently, the absolute overlap is close to \(0\) or \(1\) with nearly equal probabilities. These fluctuations would be visible at fixed bonds, even after taking the absolute value to remove the effect of a global spin flip. We construct both behaviors on nearly the same set of lattice sites. More generally we prescribe the proportions of many such groups and control the joint law for any number of replicas.

\subsection{Model and target laws}
Use the Edwards--Anderson model \cite{EA} on a finite induced subgraph \(G\) of \(\Z^3\). We identify \(G\) with its occupied sites and keep every nearest-neighbor edge between them. The bonds \(\omega_e\) on undirected lattice edges are independent standard normals. Graphs are deterministic and common edges carry the same bonds. At zero field with free boundaries the weight of a spin configuration \(\sigma\in\{-1,1\}^G\) is
\[
 \exp\Big(\beta\sum_{xy\in E(G)}\omega_{xy}\sigma_x\sigma_y\Big),
 \qquad 0<\beta<\infty.
\]
Given the bonds, draw independent replicas \(\sigma^1,\sigma^2,\ldots\) and let \(\mu_G\) be the conditional law of the array
\[
 R_{ab}=\frac1{|G|}\sum_{x\in G}\sigma_x^a\sigma_x^b,\qquad a<b.
\]
Write \(\ang{\cdot}\) for thermal expectation and \(\E\) for disorder expectation. For any array law \(\mu\) put
\begin{align*}
 q(\mu)&=\int R_{12}^2\,d\mu, & Q(G)&=\E q(\mu_G),\\
 v(\mu)&=\Var_\mu |R_{12}|, & V(G)&=\E v(\mu_G).
\end{align*}
In \(V\) the variance is taken before averaging over bonds. It is at most \(1/4\).

For three replicas write \(s_1\le s_2\le s_3\) for the ordered values of
\(|R_{12}|,|R_{13}|,|R_{23}|\) and put \(\Delta=s_2-s_1\).
Absolute ultrametricity requires \(\Delta=0\). For site overlaps,
\begin{equation}\label{eq:gap}
 0\le\Delta\le(1-s_1)/2\le 1/2.
\end{equation}
Indeed, flip replicas to make the two larger correlations nonnegative. Averaging \(xy+xz\le1+yz\) for signs at each site gives \(2s_2\le s_2+s_3\le1+s_1\).

Our targets are the laws
\begin{equation}\label{eq:target}
 P(w)=\operatorname{Law}\left(\left(\sum_{i\ge1}w_i\varepsilon_i^a\varepsilon_i^b\right)_{a<b}\right),
 \qquad w_i\ge0,\qquad \sum_iw_i\le1,
\end{equation}
where the signs are independent and fair over both \(i\) and \(a\). Missing mass contributes zero to every off-diagonal entry. We will use the four lists
\begin{equation}\label{eq:four}
 w^{(1)}=(1),\quad w^{(2)}=(1/2,1/2),\quad
 w^{(3)}=(1/2,1/4,1/4),\quad w^{(4)}=().
\end{equation}
The last list is empty. We pad finite lists with zeros.

To compare laws on the first \(r\) replicas let \(d_r=\binom r2\) and put
\[
 W_r(\mu,\nu)=\inf\E_{\mathrm{cpl}}\frac1{d_r}
       \sum_{1\le a<b\le r}|R_{ab}-R'_{ab}|.
\]
The infimum is over couplings of the two \(r\)-replica marginals. Use
\[
 D(\mu,\nu)=\sup_{r\ge2}W_r(\mu,\nu),\qquad
 d_0(\mu,\nu)=\sum_{r\ge2}2^{1-r} W_r(\mu,\nu).
\]
Thus \(D\) controls the mean error per pair uniformly in \(r\).
We take limits in the weak topology on the space \(\mathcal M\) of probability laws on the compact countable product \([-1,1]^{\{(a,b):a<b\}}\). This space of laws is compact. Each \(W_r\) metrizes weak convergence of its finite marginals, which together determine the law. Summability of the tails gives the metric \(d_0\) for the weak topology, and \(D\) is lower semicontinuous. A limit in distribution of random laws is taken with values in \(\mathcal M\). We call a law \emph{smooth} if every finite set of distinct off-diagonal coordinates has a compactly supported \(C^\infty\) density on its Euclidean space.

\subsection{Main results}

\begin{theorem}[Sparse additions]\label{th:finite}
Fix \(0<\eta<1/10\). For every sufficiently large fixed finite \(\beta\) depending on \(\eta\), and every \(f\colon\N\to\R\) tending to infinity, there are deterministic finite induced pairs \(A_j\subset B_j\) in \(\Z^3\) with \(|A_j|\to\infty\) and
\[
 Q(A_j)\ge1-\eta,\qquad Q(B_j)\longrightarrow0,\qquad
 |B_j\setminus A_j|\le f(|A_j|).
\]
Each added site has two neighbors, both in \(A_j\). The minimum pairwise maximum-norm distance between added sites tends to infinity.

Every intermediate set \(A_j\subseteq G\subseteq B_j\) induces a connected graph of maximum degree three. There are common containing cubes \(\Lambda_j\) and a uniform \(C\) with
\[
 |G|\ge|\Lambda_j|/C,\qquad \max_{z\in\Lambda_j}\dist_\infty(z,G)\le C.
\]
For an absolute \(\kappa>0\), after any deletion of at most \(|B_j|^\kappa\) vertices or edges, one component contains at least \((1-o(1))|G|\) vertices, uniformly in \(G\) and the deletions.

Among the intermediate graphs there is a finite list of labels, independent of \(j\), with graphs \(G_{j,\ell}\). Write \(\mu_{j,\ell}=\mu_{G_{j,\ell}}\).
\begin{enumerate}
\item A deterministic assignment \(w\mapsto\ell(w)\) works for every list in \eqref{eq:target}. For all large \(j\), with probability at least \(1-\eta\) over the common bonds,
\[
 D(\mu_{j,\ell(w)},P(w))\le \eta^2/100\qquad\text{for all }w.
\]
\item Number the four labels for \eqref{eq:four} in the order shown. For all large \(j\),
\begin{gather*}
 V(G_{j,2})\ge 1/4-\eta,\qquad
 \Prob\{v(\mu_{j,2})\ge1/4-\eta\}\ge1-\eta,\\
 \Prob\{\mu_{j,3}(\Delta\ge1/2-\eta)\ge3/8-\eta\}\ge1-\eta .
\end{gather*}
\item A chain of single-site additions goes from label 1 to label 4 through 2 and 3 in order. Choose deterministically at each \(j\) any graph on this segment or any labelled graph. Every limit in distribution of the resulting random laws is almost surely smooth. Every weak subsequential limit of their disorder averages is smooth as well. For each fixed finite number of replicas, the thermal probability of any tie between distinct absolute overlaps tends to zero in disorder mean.
\item For each \(u\in[\eta,1-\eta]\) there are deterministic choices on the segment with \(Q\to u\). For each \(v_*\in[\eta,1/4-\eta]\) there are, separately, such choices with \(V\to v_*\).
\end{enumerate}
\end{theorem}

The probability bound in part 1 is at each size. Smoothness concerns limits of the indicated choices. At finite size the law is discrete. The full interval of subsets includes \(B_j\), whose conditional laws converge in disorder probability to the point mass at the zero array, since \(Q(B_j)\to0\).

\begin{theorem}[One increasing exhaustion]\label{th:exhaust}
For the same \(\eta,\beta\) there is a deterministic increasing exhaustion of \(\Z^3\) by finite connected induced graphs \(G\). Each occupies a uniformly positive fraction of a containing cube. Deleting at most \(|G|^\kappa\) vertices or edges leaves a component of size at least \((1-o(1))|G|\). The exhaustion is non-F{\o}lner.

Almost surely in a single lattice disorder, the weak subsequential limits of \(\mu_G\) contain a compact connected set \(K\) of smooth laws with
\[
 q(K)\supseteq[\eta,1-\eta],\qquad v(K)\supseteq[\eta,1/4-\eta].
\]
Some \(\mu\in K\) satisfies \(\mu(\Delta\ge1/2-\eta)\ge3/8-\eta\). For each member of \(K\), absolute ultrametricity fails almost surely on every triple.

The full set of subsequential limits contains the point mass at the zero array. It also contains, for every \(w\) in \eqref{eq:target}, a smooth law within \(D\)-distance \(\eta^2/100\) of \(P(w)\). The set \(K\) and the subsequences may depend on the bonds.
\end{theorem}

\subsection{How the construction controls a law}

The two endpoint bounds for \(Q\) with the sparse allowance and the common covering cubes are due to \cite[Theorem~1]{Sparse}. We use the construction in its proof, especially the dependence of a two-terminal correlation on completion of a loop. In a different construction, \cite[Theorems~1 and~2]{Cubic} obtains order with two-sided intrinsic cubic volume growth and a stationary infinite-volume consequence. Here long paths of degree-two vertices preclude that lower growth bound. In the exhaustion a positive fraction of sites have missing lattice neighbors. The results leave open the overlap behavior on ordinary cubes and the number of infinite-volume pure states.

Independent blocks can already defeat ultrametricity in random energy models. See Bolthausen and Kistler~\cite[\S2.1, M3]{BK} and Arguin and Kistler~\cite[\S3]{AK}, who also study the effect of a perturbation on the covariance overlap. Chen~\cite[\S8]{Chen} gives a non-ultrametric example with Gibbs states drawn conditionally on a common label in a mixed model. Here all replicas come from a single finite-volume Gibbs measure. The absolute site overlaps violate ultrametricity even without conditioning on labels. The volume sequence matters in this assertion.

The order of averaging also matters. For Gaussian power-law systems, Franz, Parisi and Ricci-Tersenghi~\cite[Theorem~1]{FPR} obtain fluctuations of the magnitude of the overlap within a disorder sample. We approach the full variance bound on \([0,1]\) by adjusting the geometry. In the random-field Ising model studied by Chatterjee~\cite[Theorems~2.1, 2.2 and~2.7]{Ch}, a failure of the Ghirlanda--Guerra identities is compatible with ultrametricity. We test the two properties separately.

The main issue is how to divide a connected system into groups that choose signs nearly independently, with the same bonds for many choices of the division. We build equal blocks with two kinds of connections in Section~\ref{sec:geometry}. Permanent paths keep almost all sites in one component even under many deletions. A second set of connections controls the signs. Filling sparse holes along these connections weakens them in mean square. We fill between groups and keep the holes within groups.

A single choice of attachment sites must allow each proposed group to order. Section~\ref{sec:conditional} proves the needed estimate after fixing all attachments between groups. Section~\ref{sec:comparison} removes weak interactions at a cost small simultaneously along a chain of additions. Section~\ref{sec:selection} then couples each group to the spin at one random site, giving the independent signs in \eqref{eq:target}. To make the limits smooth we reserve a small fraction of the blocks for groups of many different sizes. At each large Fourier frequency a whole scale of groups reduces the characteristic function in every direction. Section~\ref{sec:density} gives the estimate, and Section~\ref{sec:exhaust} uses its uniformity to pass to one exhaustion.

\section{Keeping connections after the signs separate}\label{sec:geometry}

We describe the inputs from \cite[\S\S2--4]{Sparse} and the technical supplement \cite{Net} shared by \cite{Cubic,Sparse}. The graph before routing is called logical. Every logical edge becomes a path of exactly \(L\) physical edges with a fresh interior. Bonds and spin observables always refer to the physical graph. Put \(t=\beta/L\). We first obtain geometric constants uniform in \(L\) and sufficiently large \(t\). This lets us choose one even \(L\) before fixing \(\beta\).

For a network joined to the rest only at two terminals, let \(U\) be their spin correlation in isolation. Summing its other spins gives a weight proportional to \(1+Uuv\) at terminal signs \(u,v\), by spin flip. Equivalently the interaction in the exponent is \(guv\) with \(g=\atanh U\). Summing a shared terminal multiplies the \(U\)'s in series \cite[\S III, (3.1)]{CE}. A piece attached at just one vertex gives a constant. We will sum out the interiors of the connections between blocks, keeping track of their volume separately.

\subsection{Blocks, wires and attachment sites}\label{sec:blocks}

Use the parameters in \cite[\S3.2]{Sparse}. Fix
\[
 d=2.8,\qquad 1+\frac{\log 3}{\log(2\cdot509/500)}<p<d .
\]
Choose \(0<\theta\le10^{-3}\) sufficiently small that
\begin{equation}\label{eq:growthpars}
 \nu=\frac{1-4\theta}{p},\qquad
 q_0=\frac{(1+2\theta)[3\theta+(1+2\theta)^9]}{\nu}
 \quad\text{satisfy}\quad (1+2\theta)q_0<d.
\end{equation}
This is possible since \(q_0\to p\) as \(\theta\downarrow0\).

A bottom block is the mesh of \cite[\S7, \emph{Bottom meshes}]{Net}. Set
\[
 l=\lceil t^{3/8}\rceil,\qquad s_0=l^2,\qquad n_0=s_0^2.
\]
In an \(s_0\) by \(s_0\) square array of five-cycles use four vertices of each cycle for the compass directions and join facing vertices of adjacent cycles. The fifth vertex is a \emph{socket}, of degree two with one incidence available. There are \(n_0\) sockets per mesh. Each physical mesh has
\(5n_0+(L-1)(7n_0-2s_0)\ge Ln_0\) sites. Paths of length \(O(Ls_0)\) within the mesh suffice to reach every physical site from one specified site, by following rows and columns.

At an ordinary level \(i\ge1\) put
\[
 x=n_{i-1},\qquad m_i=\lceil x^\theta\rceil,\qquad
 n_i=m_i x,\qquad x^{1+\theta}\le n_i\le x^{1+2\theta}.
\]
A block contains \(m_i\) children of level \(i-1\). Join each unordered pair of children by \(m_i\) labelled contacts between sockets. The count \(n_i\) includes all sockets, used or free. The interiors of all these contacts are disjoint and fresh. Each consists of a two-terminal wire and two paths, called tails, one at each end. The total tail length is \(\lceil c_* t\log m_i\rceil\) logical edges split as evenly as possible, with \(c_*\) from \cite[\S3.5]{Sparse}. Both tails have length at least \(t\) for large \(t\).

We use the Gaussian wires in \cite[\S3.2]{Sparse}, constructed in \cite[\S\S9--10]{Net}. With \(T>1\) fixed there, take a fixed copy type of height \(\lceil\nu\log_T x\rceil\), independently of the outer attachment choices. The wire is subcubic, meaning maximum degree at most three, with terminal degrees at most two. Its logical size is at most \(A_1 x^{1-4\theta}\), terminal distance at least \(x^\nu\), and intrinsic logical balls at all centers have size at most \(C(1+r)^d\) for radius \(r\). Its isolated physical transmission satisfies \(\E U^2\ge1/2\). These bounds use the same subdivision as the rest of the graph. We leave the interior construction of every wire unchanged.

Take ordinary levels up to \(J-1\), and put \(n=n_{J-1}\). At the last level \(J\) we use \(h\le n^\theta\) children and at most \(n^\theta\) contacts of all kinds per child pair. We next give the rules for choosing the sockets, including those at level \(J\).

\paragraph{Feasible lists.}
Follow \cite[\S3.3]{Sparse} and \cite[\S7, \emph{Reserving attachment sites}]{Net}. At levels \(i\le10\) use the same partition of each mesh into squares of \(l\) by \(l\) sockets as the \(i\)-units. For \(i>10\) the \(i\)-units are the level-\((i-10)\) blocks. The units are nested. A list gives one socket for each labelled endpoint in its required child. In each \(i\)-unit allow at most one endpoint of all levels \(\ge i\) combined. A level-\(i\) endpoint marks its entire \(i\)-unit. Sockets outside all marks through level \(i\) are free through \(i\).

For \(x=n_{i-1}\) an \(i\)-unit has size \(u_i\) in sockets, and a child supplies at most \(4x^{2\theta}\) endpoints at level \(i\), also at the top. Hence
\begin{equation}\label{eq:marks}
 \frac{u_i}x\le x^{-8\theta},\qquad
 \frac{4x^{2\theta}u_i}{x}\le f_i:=4x^{-6\theta},\qquad
 F:=\sum_{i\ge1} f_i=o(1)\quad(t\to\infty).
\end{equation}
Here and in upper bounds on sums we continue the ordinary size recursion indefinitely. Indeed \(u_i\le\sqrt x\) for \(i\le10\), and later \(u_i\le x^{(1+\theta)^{-9}}\) with \(1-(1+\theta)^{-9}\ge8\theta\). Inside any child the lower marks take at most the sum of the preceding \(f_i\)'s as a fraction of its sockets, by counting in the corresponding subblocks. Choosing free sockets upwards and excluding each newly used unit leaves choices throughout. Nestedness prevents every smaller-unit collision. This proves feasibility and in particular no socket is used twice.

\paragraph{Volume.}
Each ordinary contact adds \(O(A_1x^{1-4\theta}+t\log x)\) logical vertices and edges. The mesh count and the endpoint cap bound the fraction of physical sites outside the bottom meshes within any ordinary block by
\begin{equation}\label{eq:interiors}
 G_* = C\sum_{i\ge1}\left(A_1 n_{i-1}^{-2\theta}
       + t n_{i-1}^{-1+2\theta}\log n_{i-1}\right)=o(1)
       \quad(t\to\infty).
\end{equation}
The bounds \(F,G_*\) decay faster than \((\log t)^{-1/4}\), since
\(n_{i-1}\ge n_0^{(1+\theta)^{i-1}}\) and \(n_0\ge t^{3/2}\).
All top children have the same physical size between \(Ln\) and \(CLn\), independent of the list, because all counts and pieces are fixed. In particular, as \(J\to\infty\) at fixed \(t\), level-\((J-1)\) contact interiors occupy a vanishing fraction of each top child by the corresponding single term of \eqref{eq:interiors}.

\subsection{Two kinds of top contact}\label{sec:top}

The first kind follows \cite[\S\S4.1 and 4.4]{Sparse}. At the sockets use two tails of \(\lceil t\rceil\) logical edges each. Between them place the wire for \(x=n\) and a chain of \(N=h^2\) units in series. Each unit is a four-cycle with a diagonal, followed by an exit edge. Its transmission runs between the corners off the diagonal and then along the exit edge. The diagonal endpoints have degree three. Each other corner has just one incidence outside the cycle.

After subdivision, interrupt a unit by removing the midpoint of the diagonal path. The two dangling pieces have no effect on transmission. The two paths around the cycle between the diagonal endpoints have length \(2L\) with marked terminals at distance \(L\), and the added diagonal has length \(L\). Thus the lemma \emph{Two moments of a loop} in \cite[\S2]{Sparse}, with parameters \(2L,L,L\), gives for each fixed even \(L\) and sufficiently large \(\beta\)
\[
 0<b<a<1,
\]
where \(a,b\) are the second moments of the interrupted and complete unit transmissions respectively. Indeed the limiting coefficient of \(\beta^{-1}\) in the loss of second moment is larger with the diagonal, and the independent exit multiplies both second moments by the same positive factor.

Set
\begin{equation}\label{eq:topcount}
 \lambda=\log(a/b),\qquad M=\left\lceil b^{-N}\exp(-\lambda h/2)\right\rceil .
\end{equation}
Use \(M\) contacts of this kind per pair. In \(A\) interrupt one unit per consecutive group of \(h\) units in each chain, giving \(h\) interruptions per contact. We call such a contact \emph{active}. Filling all of them makes the contact \emph{complete}. In \(B\) every contact is complete.

We add a second kind of contact. Use \(D_n=\lfloor n^{\theta/4}\rfloor\) permanent paths per pair, each a simple path of \(\lceil n^\nu\rceil\) logical edges. They have distinct sockets under the same list rules and fresh interiors. With \(h\) fixed choose \(J\) as large as needed so that
\begin{equation}\label{eq:caps}
 h\le n^\theta,\qquad M+D_n\le n^\theta,\qquad
 h^2\le t\log n,\qquad n^\nu>4t
\end{equation}
and \(f(k)\ge hM\binom h2\) for every \(k\ge hn\). The last condition is possible by divergence alone and suffices since \(|A|\ge hn\). All subsequent lower bounds on \(J\) are compatible with these choices.

Both kinds of contact have logical size \(O(A_1n^{1-4\theta}+t\log n)\) and terminal distance at least \(n^\nu\). Their interiors together occupy at most a fraction
\begin{equation}\label{eq:tau}
 \tau_j=C\left(A_1n^{-2\theta}+t n^{-1+2\theta}\log n\right)=o(1)
\end{equation}
of any intermediate physical graph, by the same count as in \eqref{eq:interiors}. Here \(j\) indexes the eventual sequence with \(h\to\infty\) and \(J\) sufficiently large at each \(h\). In particular the overlap on the union of the full top children differs from the all-site overlap by at most \(2\tau_j\) on every configuration. The full children include all their lower contact interiors.

\subsection{Routing and separation}\label{sec:routing}

We check that the extra paths allow the same uniform subdivision as in \cite[\S\S3.6 and 4.2]{Sparse}. Consider the complete logical graph, which is simple, connected and subcubic by construction. We need a uniform bound \(C(1+r)^d\) on each intrinsic ball of radius \(r\ge1\). Let \(i\) be least with \(n_{i-1}^\nu>2r\).

If \(i>J\), the whole graph has size \(O(hn)=O(n^{1+\theta})\) and \(2r\ge n^\nu\), with \((1+\theta)/\nu<d\). Otherwise the ball meets at most one level-\((i-1)\) block. A passage to another would cross an entire contact of level at least \(i\), of length greater than \(2r\).

For \(i=1\) we have \(2r<n_0^\nu<s_0<t\). A ball meeting a mesh can reach only initial portions of the incident contacts, including the permanent paths. Excursions along such portions can be erased on walks between mesh sites through the center. Hence the mesh sites project into a square of side at most \(4r+1\), meeting \(O((1+r/l)^2)\) first-level units. Each supplies at most one endpoint of any level. Thus the mesh and paths cost \(O((1+r)^2)\), using \(r<l^2\).

For \(1<i\le J\) put \(x=n_{i-1}\le(2r)^{(1+2\theta)/\nu}\). A visited level-\((i-1)\) block costs \(O(x)\). For levels \(i\) through \(i+9\) the number of endpoints there is bounded by the following quantity, which we also define for \(i=1\) with \(x=n_0\) for the pair test below,
\begin{equation}\label{eq:incidence}
 H_i:=1+\sum_{k=i}^{\min(i+9,J)}4n_{k-1}^{2\theta}\le41x^{3\theta}.
\end{equation}
We count each level in the relevant child or ancestor and use \(2(1+2\theta)^9<3\). Each such contact costs \(O(x^{(1+2\theta)^9})\), using \(t\le x^{2/3}\). The total is \(O((1+r)^{q_0})\) by \eqref{eq:growthpars}. All still higher levels together have at most one endpoint in the block, by protection of the level-\(i\) ancestor as an \((i+10)\)-unit. The extra one in \eqref{eq:incidence} covers this endpoint too.

It remains to count a single exceptional contact, also covering the case where the ball misses all the relevant blocks. A permanent path contributes \(O(1+r)\) sites by counting from its ends and from the center if inside. The same argument applies to tails and to the chain, using its successive unit indices with bounded fibers. If the ball meets both a wire and its exterior, a walk through the center from an exterior point gives, after last entry, a path of length at most \(2r\) from a terminal to each visited wire site. Otherwise a ball contained in a wire is intrinsic to it. The all-center wire bound completes the count.

The theorems \emph{Dense placement} and \emph{Equal routing in three dimensions} in \cite[\S2]{Net} now apply since \(d<3\). For a logical graph of size \(s\) we get positions in the lattice cube \([0,m]^3\) with \(m+1\asymp s^{1/3}\), steps at most one in maximum norm, fibers of size at most an integer \(F_0\), and every cube point within \(F_0\) of an image. With
\[
 M_0=32(F_0\,101^3+1),\qquad L=40M_0
\]
the routing gives an induced copy of the exact subdivision. Each original vertex is within \(2M_0\) of its scaled position at scale \(2M_0\). All sites lie in
\([-2M_0-L,2M_0m+2M_0+L]^3\). Projecting to the scaled cube and using the image bound puts each point within bounded distance of an original vertex. These \(s\) vertices all survive, and the cube volume is \(O(s)\). The constants used to fix \(L\) are uniform over the parameters in \eqref{eq:caps}. We may therefore fix \(L\) first, take any sufficiently large finite \(\beta=Lt\), then choose \(h,J\) as above.

Finally choose the interrupted sites after routing, as in \cite[\S4.3]{Sparse}. Independently choose one candidate midpoint uniformly per group of \(h\) units. For two candidates in different groups at maximum-norm distance at most \(\lfloor h^{1/6}\rfloor\), the event that both are chosen has probability \(h^{-2}\). It is independent of the collection of events involving neither group. By the lattice point count at most
\(b'=2h(2\lfloor h^{1/6}\rfloor+1)^3\) other events use one of the groups. The symmetric Lov\'asz local lemma applies for large \(h\), since \(e h^{-2}(b'+1)\to0\). Fix a successful choice deterministically for each list. Each omitted midpoint has two retained neighbors. The alternate routes around its cycle keep the graph connected, including both dangling pieces. Every intermediate graph is induced by its sites.

\subsection{Survival under deletions}\label{sec:survival}

Sample the complete list uniformly among all feasible labelled assignments. In each top child call its level-\((J-2)\) subblocks grandchildren. We want all permanent path endpoints in a given top child to be in distinct grandchildren. Condition on every endpoint except one such endpoint. Its remaining choices are uniform on at least
\[
 (1-F)n-O(n^{2\theta})u_J\ge n/2
\]
sockets, since the lower marks are fixed and every other top endpoint excludes at most one \(J\)-unit. Each grandchild contains \(n/m_{J-1}\) sockets. The probability of any collision is at most
\begin{equation}\label{eq:collision}
 C h^3D_n^2/m_{J-1}=o(1)
\end{equation}
if \(J\) is sufficiently large at each \(h\), since \(m_{J-1}\ge n^{\theta/(1+2\theta)}\). We will impose this event when selecting a list.

Set \(\kappa=\theta/5\) and take \(J\) large enough that
\(2|B|^\kappa<\min(D_n,m_{J-1})\), possible since \(|B|=O(Lhn)\). Suppose the endpoints are in distinct grandchildren as required. After \(k\le2|B|^\kappa\) vertex deletions, discard each grandchild touched by a deletion. In any top child this costs at most \(k/m_{J-1}=o(1)\) of its grandchild volume. Any two untouched grandchildren there are still joined by at least one of their \(m_{J-1}\) internally disjoint contacts. Level-\((J-1)\) interiors cost \(o(1)\) of the child volume even if ignored in the count.

For any two top children a deletion spoils at most one of their permanent paths, counting even the paths incident to discarded grandchildren. This uses the distinctness event and disjoint interiors. Since \(k<D_n\), the large connected pieces in all children are connected to one another. Equation~\eqref{eq:tau} completes the volume bound for every intermediate graph. Edge deletions, also in combination with vertex deletions, are covered by discarding one endpoint per deleted edge for this lower bound. The factor two in the budget will allow an attachment in Section~\ref{sec:exhaust}.

\section{Order inside a group with external endpoints fixed}\label{sec:conditional}

Partition the \(h\) top children into nonempty parts. For a part \(P\), take the spin law on its full children with the active top interactions between every pair in \(P\). These are obtained by summing the contact interiors. Omit the permanent paths and all interactions with other parts. Write \(X_P\) for the two-replica overlap averaged over the full children in \(P\), and
\[
 u_P=\ang{X_P^2},\qquad Q_P=\E u_P .
\]
Here \(u_P\) is evaluated at fixed bonds and \(Q_P\) at a fixed list. Write \(\E_{\mathrm{list}}\) for expectation over the uniform feasible list. The estimate we need holds before the geometric selection in Section~\ref{sec:survival}.

\begin{lemma}[Conditional order]\label{lem:conditional}
For any partition, fix all endpoint records of permanent paths and of top contacts across distinct parts to any values admitting completion. Conditional on these records, the variables \(Q_P\) of the different parts are independent over the remaining list choices, and
\begin{equation}\label{eq:deficit}
 \E_{\mathrm{list}}[1-Q_P\mid\text{fixed records}]
 \le\delta(t,h,n),\qquad
 \delta(t,h,n)\le C(\log t)^{-1/4}+o(1).
\end{equation}
The error tends to zero as \(h\to\infty\) and \(J\) is chosen sufficiently large at each \(h\), for fixed \(L,t\), uniformly in the parts and fixed records. This includes singleton parts and the partition into one part.
\end{lemma}

\begin{proof}
Every exclusion condition on sockets is internal to one top child, including level-\(J\) conditions. With the indicated records fixed, feasible completions therefore form a Cartesian product across parts. The conditional uniform law factors. Routing and the choice of interruptions can depend on the entire list. Nevertheless each active interaction has the same law for every such choice. Indeed its transmission is a product of independent factors with exactly \(h\) interrupted units. Multiplication in series ignores the order, and equal subdivision makes the physical lengths exact. Different contacts use disjoint fresh bonds. We can also index the child bonds on their abstract subdivisions before routing. This proves that \(Q_P\) depends only on its own list data and the fixed records, giving the claimed independence.

\paragraph{A test of two children.}
We adapt the freezing argument of \cite[\S3.4]{Sparse} and \cite[\S8, \emph{Freezing all but one pair}]{Net}. Take two sibling children \(C,C'\) in the part at any level \(i\). Freeze every endpoint record except those of their \(m\) contacts under test, where \(m=m_i\) below the top and \(m=M\) at the top. The sets \(I,I'\) of sockets free through \(i-1\) in the two children are fixed, each of size at least \((1-F)x\) for \(x=n_{i-1}\). The remaining labelled pairs are independent uniform draws from \(I\times I'\) with replacement, conditioned on feasibility. Every feasible completion of these records has the same weight.

All conflicts with lower endpoints have been excluded by the marks. By nestedness the remaining conflicts occur if an \(i\)-unit is shared with a frozen endpoint of level at least \(i\) or with another fresh endpoint. There are at most \(H_i\) frozen endpoints of these levels in either child by \eqref{eq:incidence}, including the records of omitted interactions. A union bound gives a cost, for tests valued in \([0,1]\), of at most
\begin{equation}\label{eq:frozen}
 \frac{2m(H_i+m)u_i}{(1-F)x}\le C x^{-4\theta}.
\end{equation}
Indeed the cost of conditioning in total variation is the unrestricted probability of failure.

After summing the tested contact interiors the remaining interactions can be sampled before these fresh draws, independently of them. The tested interactions are independent copies of a centered \(g\), independent of the endpoints and base law, with positive variance and finite third absolute moment. The moment estimates are given below. Even unrestricted draws that repeat an endpoint give well-defined tilts of this base law.

We use the lemma \emph{Random contacts} in \cite[\S8]{Net}, equivalently the lemma \emph{Contact comparison} of \cite{Cubic}. For any fixed base spin law on finitely many spins, disjoint nonempty sets \(I,I'\), and the unrestricted draws just described, add the \(m\) scores \(g\sigma_y\sigma_{y'}\). For two replicas from the same resulting law,
\[
 \E\ang{(R_I R_{I'})_-}
 \le D_{\rm Ch}(\sqrt{m\E g^2})+Cm\E|g|^3 ,
 \qquad z_-=\max(0,-z),
\]
where \(R_I,R_{I'}\) are the respective site means of the replica products. The expectation here includes the fresh draws. The function \(D_{\rm Ch}\) is at most one and is \(O(\log\log v/\log v)\) at large argument \(v\). This bound uses Chan's linear positivity theorem \cite[Theorem~3, (11)--(12)]{Chan} after Gaussian replacement. The pair-product vector \((\sigma_y\sigma_{y'})_{I\times I'}/\sqrt{|I||I'|}\) has norm one and replica inner product \(R_I R_{I'}\) \cite[\S12.5, after Lemma~12.12]{Survey}, \cite[\S5.1, (14)]{Chan}.

Let \(r_C\) be the sum of replica products over the free sockets \(I\) divided by \emph{all} \(x\) sockets in \(C\), and similarly for \(C'\). Multiplying by the two free fractions and using \eqref{eq:frozen} gives
\begin{equation}\label{eq:pair}
 \E\ang{(r_C r_{C'})_-}
 \le D_{\rm Ch}(\sqrt{m\E g^2})+Cm\E|g|^3+Cx^{-4\theta}
\end{equation}
with the feasible sampling and all the indicated conditioning.

\paragraph{Strength of the two kinds of interaction used in the test.}
For ordinary levels the Gaussian tail choice in \cite[\S3.5]{Sparse} gives
\(\sqrt{m_i\E g_i^2}\ge c m_i^\gamma\) and \(m_i\E|g_i|^3\le C m_i^{-\gamma}\) for a fixed \(\gamma>0\). More precisely,
\[
 \kappa_s=\frac1{\sqrt{2\pi}}\int_{\R}(1-|\tanh z|^s)\,dz,
 \qquad 1/\kappa_3<c_*<1/\kappa_2.
\]
The hypotheses there are the tails of Section~\ref{sec:blocks}, independent Gaussian bonds and \(\E U^2\ge1/2\) for the wire. A fresh tail sign gives symmetry. Thus \eqref{eq:pair} is at most
\begin{equation}\label{eq:ordinary}
 e_i=C\big((\log m_i)^{-1/2}+m_i^{-\gamma}+x^{-4\theta}\big).
\end{equation}

For top contacts write \(g_A,g_B\) for the active and complete interactions, and \(b_3\) for the third absolute moment of the complete unit transmission. Then \(0<b_3<b\). As in \cite[\S4.4]{Sparse}, with the third bound below also valid at every partial completion,
\begin{equation}\label{eq:moments}
 \begin{aligned}
 M\E g_A^2&\ge c_{\beta,L}M a^h b^{N-h}
              \ge c_{\beta,L} e^{\lambda h/2},\\
 \E g_B^2&\le\beta^2 b^N,\\
 \E|g|^3&\le \E|\beta\omega_e|^3\, b_3^{N-h}.
 \end{aligned}
\end{equation}
Indeed \(|\atanh u|\ge |u|\), the tails have fixed positive transmission second moments, and the wire contributes at least \(1/2\). For either upper bound reserve one physical tail edge and use \(\atanh(xy)\le y\atanh x\) for \(0\le x,y<1\). Keep all \(N\) complete units for \(g_B\), and at least \(N-h\) complete units for any version. The reserved sign gives symmetry. Since \(N=h^2\), \(M b_3^{N-h}\) decays exponentially in \(h^2\). It follows that the right side of \eqref{eq:pair} for an active top pair, denoted by \(e_{\rm top}\), is \(o(1)\).

\paragraph{Passing to all physical sites.}
For \(m'\) signed child values \(r_a\), the product of their positive and absolute negative sums is \(\sum_{a<b}(r_a r_b)_-\). Twice the smaller sum bounds the loss by
\[
 \frac1{m'}\sum_a|r_a|-\left|\frac1{m'}\sum_a r_a\right|
 \le\frac2{m'}\sqrt{\sum_{a<b}(r_a r_b)_-}.
\]
This is the cancellation estimate of \cite[\S\S5.2--5.3, (16)--(19)]{Chan}. Jensen's inequality bounds the expected loss by \(\sqrt{2e_i}\), uniformly in \(m'\), and by \(\sqrt{2e_{\rm top}}\) within \(P\) at the last step. For a singleton the last loss is zero. Below the top, new marks cost at most \(f_i\) at level \(i\) because the denominator includes all sockets.

To start the averaging, fix all bonds except a physical mesh edge \(e\). The endpoint product has thermal mean \(\tanh(\beta\omega_e+b')\), where \(2b'\) is its log odds without the edge. The edge is fresh also in the law of \(P\). The probability that the two replica products at its ends differ, averaged over this edge, is
\[
 \tfrac12\E_{\omega_e}\sech^2(\beta\omega_e+b')\le 1/(2\beta)
\]
by the Gaussian density bound. See \cite[\S3.4]{Sparse} and the related local estimate of Contucci and Unguendoli \cite[(14)--(16)]{CU}. Along the mesh paths of length \(O(Ls_0)\) this implies that both the socket mean and the physical mesh mean differ from a fixed mesh overlap sign by \(O(s_0/t)\) in expected absolute value.

Telescope the losses within the same law of \(P\). Equal mesh sizes give equal weights to the mesh means. Restoring marked sockets costs at most \(F\), replacing the mesh means costs \(O(s_0/t)\), and including other physical sites costs at most \(2G_*\). Thus with the conditioning of the lemma the expected \(1-|X_P|\) is bounded by
\[
 C\left(s_0/t+F+G_*+\sum_{i<J}\sqrt{e_i}+\sqrt{e_{\rm top}}\right).
\]
The sum is \(O((\log t)^{-1/4})\) by \eqref{eq:ordinary} and
\(\log m_i\ge\theta(1+\theta)^{i-1}\log n_0\). Now \(1-X_P^2\le2(1-|X_P|)\) gives \eqref{eq:deficit}.
\end{proof}

\section{Removing weak interactions at common bonds}\label{sec:comparison}

For a fixed list, sum out all top interiors. Compare the resulting law on the full children with the law obtained by omitting every permanent path and a specified subset of the complete top contacts. Call the latter law reduced. Its overlap is normalized by the union of the full children. We need a simultaneous comparison even when the number of graphs on a chain is exponential in \(h^2\).

\begin{lemma}[Uniform comparison and jumps]\label{lem:comparison}
For at most \(\exp(O_\beta(h^2))\) predetermined comparisons of the above kind, the maximum \(D\)-distance between the actual all-site law and its reduced law tends to zero in probability and in mean. Along any predetermined chain of single-site additions from \(A\) to \(B\), the maximum \(D\)-distance between successive actual laws tends to zero in probability and in mean. Both assertions are uniform in the deterministic list.
\end{lemma}

\begin{proof}
The reserved-edge argument of \eqref{eq:moments} bounds the second moment of a permanent path interaction by
\[
 \beta^2\big(\E\tanh^2(\beta\omega_e)\big)^{L\lceil n^\nu\rceil-1}.
\]
At fixed \(\beta\) choose \(J\) large enough at each \(h\) that the sum of these second moments is at most \(e^{-\lambda h}\). Define \(S_*\) as the sum of squares of all path interactions and of all the other top interactions evaluated in the complete graph \(B\). Thus
\begin{equation}\label{eq:budget}
 \E S_*\le e^{-\lambda h}+C_\beta h^2 M b^N
 \le C'_\beta h^2e^{-\lambda h/2}.
\end{equation}
With probability tending to one we have \(S_*\le a_h:=e^{-\lambda h/4}\).

For one comparison let \(\nu_0\) denote the reduced one-replica probability and \(\nu_g\) the full marginal on those spins. Write \(U_g=\sum_e g_e\sigma_{x_e}\sigma_{y_e}\) for the omitted scores and \(S'=\sum_e g_e^2\), summing over omitted terms only. We have
\[
 H(\nu_0\mid\nu_g)=\log\int e^{U_g}\,d\nu_0-\int U_g\,d\nu_0.
\]
Conditional on the retained bonds and omitted magnitudes, the omitted signs are independent fair signs by the fresh tail or path edges. The conditional expectation of this relative entropy is at most \(S'/2\) by Jensen's inequality and \(\cosh x\le e^{x^2/2}\).

Changing one sign changes the entropy by at most \(4|g_e|\). Reveal signs successively. The increments of the martingale of conditional expectations are centered and have conditional range length at most \(4|g_e|\). For a centered variable in an interval of length \(b'\), the log moment generating function at \(z\) is at most \(z^2(b')^2/8\), since its second derivative is a tilted variance bounded by \((b')^2/4\). Multiplying the conditional bounds and optimizing yields, for \(u>0\),
\begin{equation}\label{eq:entropy}
 \Prob\{H>S'/2+u\mid\text{retained bonds, omitted magnitudes}\}
 \le \exp(-u^2/(8S'))
\end{equation}
when \(S'>0\), and \(H=0\) otherwise. The total variation distance is at most \(\sqrt H\). Indeed Jensen gives
\[
 H\ge-2\log\sum\sqrt{\nu_0\nu_g}
 \ge\sum(\sqrt{\nu_0}-\sqrt{\nu_g})^2 ,
\]
and Cauchy--Schwarz gives the stated bound.

For each comparison \(S'\le S_*\), because only permanent paths and complete contacts were omitted. Use \eqref{eq:entropy} on \(S'\le a_h\) with \(u=h^{-2}\). The probability that any entropy exceeds \(a_h/2+h^{-2}\) is at most
\[
 \Prob(S_*>a_h)+\exp\big(O_\beta(h^2)-h^{-4}/(8a_h)\big)=o(1).
\]
Here the common bound enters by event inclusion only. Conditioning on \(S_*\) or on other versions of the interactions could affect the sign law.

Couple the one-replica configurations maximally, and take independent copies of this coupling across replicas. For each pair the expected difference of overlaps on the children in absolute value is at most four times the one-replica total variation distance. Including all sites costs at most \(2\tau_j\) more. This proves the simultaneous \(D\) estimate, including convergence in mean by boundedness.

Along a monotone chain each of the \(M\binom h2\) contacts with interruptions takes at most \(h+1\) versions. The sum of their third absolute moments is \(O_\beta(h^3M b_3^{N-h})=o(1)\) by \eqref{eq:moments}. Thus the maximum magnitude among them tends to zero in probability. A single insertion changes one interaction, so the log tilt on the children has absolute value bounded by twice this maximum. A tilt bounded by \(b'\) gives a density ratio between \(e^{-2b'}\) and \(e^{2b'}\), hence vanishing total variation here. The same coupling and volume estimates prove the jump assertion.
\end{proof}

The chain has \(hM\binom h2\) insertions, within the comparison budget of Lemma~\ref{lem:comparison}. We will use one comparison per step and finitely many additional comparisons at specified graphs. No estimate simultaneous over all subsets of the missing sites is needed.

\section{Choosing the groups and one list of endpoints}\label{sec:selection}

Set \(\rho=\eta^3/10^5\). First we approximate the family \eqref{eq:target} by finitely many weight lists. Arrange the weights in decreasing order and truncate after \(k=\lceil\rho^{-2}\rceil\) terms. In the coupling with the same signs, the expected absolute error for each replica pair is at most
\[
 \left(\sum_{i>k}w_i^2\right)^{1/2}\le(k+1)^{-1/2}\le\rho,
\]
by independence, centering and \(w_{k+1}\le1/(k+1)\). Round each remaining weight down to a multiple of \(\rho/k\) at total cost at most \(\rho\). Take the resulting finite set of lists and include \eqref{eq:four} exactly. Call this set \(\mathcal W\). The assignment \(w\mapsto\ell(w)\in\mathcal W\) is deterministic, preserves the four special lists, and has \(D(P(w),P(\ell(w)))\le2\rho\).

\subsection{A common collection of small parts}

Put
\begin{equation}\label{eq:scales}
 b_m=\lceil 2^m/m^2\rceil,\qquad C_0=\sum_{m\ge1}b_m2^{-m},
 \qquad c=\rho/(2C_0).
\end{equation}
Take \(h=h_j\) increasing so fast that \(h_jc2^{-j}\to\infty\). Of the top children, put
\[
 H=4\lfloor(1-\rho)h/4\rfloor
\]
in a distinguished set. From the rest reserve \(b_m\) disjoint parts of \(\lfloor c2^{-m}h\rfloor\) children each for every \(1\le m\le j\). These \emph{small parts} fit since their total fraction is at most \(\rho/2\). Leave all remaining outside children as singletons.

For a label \(\alpha\in\mathcal W\) divide the distinguished set into parts of sizes \(\lfloor H\alpha_i\rfloor\), omitting empty parts, and leave any remainder as singletons. For this partition fill the holes of every contact between distinct parts. Within every part leave all contacts active. This defines \(G_{j,\alpha}\) once the endpoint list has been chosen. For the special labels the divisions of the distinguished set can be taken successively as
\[
 \underbrace{H}_{1}
 \ \longrightarrow\
 \underbrace{H/2,\ H/2}_{2}
 \ \longrightarrow\
 \underbrace{H/2,\ H/4,\ H/4}_{3}
 \ \longrightarrow\
 \underbrace{1,\ldots,1}_{4}.
\]
Take successive refinements by adding one site at a time, in a fixed order within each refinement. Only the contacts internal to the distinguished set change on this segment.

For clarity, the reduced laws used in Lemma~\ref{lem:comparison} always omit the permanent paths. On the chain segment we omit in addition the complete contacts across the partition into the entire distinguished set, the individual small parts and the outside singletons. This keeps every interaction within the distinguished set, even a partially filled one. At each label we also make the comparison that omits all complete contacts between its distinct parts, including those inside the distinguished set. In either comparison the small parts are independent at fixed bonds and have the same laws throughout. At \(A\) omit only the permanent paths, and at \(B\) omit everything at the top.

\subsection{Selection before drawing the bonds}

For each \(\alpha\in\mathcal W\) let \(\mathcal P_\alpha\) consist of the nonempty parts assigned to its positive weights in the distinguished set. For the deficits in Lemma~\ref{lem:conditional} set
\[
 L_\alpha=\sum_{P\in\mathcal P_\alpha}\frac{|P|}{h}(1-Q_P),
 \qquad L_A=1-Q_{\rm all},
\]
where \(|P|\) counts children and the last expression uses the single part of all \(h\) children. The expectation over lists of each \(L\) is at most \(\delta(t,h,n)\).

For the small parts apply Lemma~\ref{lem:conditional} with the distinguished set in one part, conditioning on the specified external records. Each small part has conditional probability at most \(2\delta\) of \(Q_P<1/2\), independently over parts. If \(\delta\le1/32\), the probability that at least half at scale \(m\) fail is at most
\[
 2^{b_m}(2\delta)^{b_m/2}\le 2^{-b_m}.
\]
This holds also after averaging the external records. Fix \(m_0\) so that \(\sum_{m\ge m_0}2^{-b_m}<1/8\).

The finite set \(\mathcal W\) depends only on \(\eta\). Choose \(t\) sufficiently large and then \(h,J\) sufficiently large to ensure both \(\delta\le1/32\) and \(\E_{\mathrm{list}}(L_A+\sum_\alpha L_\alpha)\le\rho/8\). Markov's inequality, the preceding bound and \eqref{eq:collision} give a deterministic feasible list with the distinct-grandchild property and
\begin{equation}\label{eq:select}
 \begin{aligned}
 L_A+\sum_{\alpha\in\mathcal W} L_\alpha&\le\rho,\\
 \#\{P\text{ small at scale }m:Q_P\ge1/2\}&\ge b_m/2
                  \qquad(m_0\le m\le j).
 \end{aligned}
\end{equation}
Thus the geometric event is imposed by selection after the thermal estimates. All these choices work for every sufficiently large fixed finite \(\beta\), with \(L\) fixed in Section~\ref{sec:routing}. We take \(J\) sufficiently large at each \(h_j\) for the vanishing errors above and below. We may discard finitely many initial stages.

\subsection{From one site to the entire replica array}

For a reduced part \(P\) choose a uniformly random physical site in its full children and use that same site in all replicas. Conditional on the bonds these replica spins are independent fair signs, even after averaging over the chosen site. Indeed each spin at any fixed site is fair by spin reversal. Use independent choices in different parts, whose reduced spin laws factor. For one replica pair let \(s\) be the product of its two sampled signs. Since \(|X_P-s|=1-sX_P\), averaging over the site and the replicas gives
\begin{equation}\label{eq:site}
 \E_{\mathrm{site}}\ang{|X_P-s|}=1-\ang{X_P^2}=1-u_P.
\end{equation}
The identity uses the full set of sites defining \(X_P\). This single coupling works for every number of replicas.

At a label \(\alpha\), the weights \(|P|/h\) of the assigned parts differ in total from \(\alpha_i\) by at most \(\rho+O(k/h)\), by the definition of \(H\) and rounding. The small parts cost at most \(\rho/2\) in absolute value. The singleton remainders have total contribution of conditional second moment at most \(1/h\), by independence and centering. The expected maximum over the labels of the weighted errors in \eqref{eq:site} is bounded by \(\sum_\alpha L_\alpha\). Consequently, with
\[
 E_j=2\rho+\max_{\alpha\in\mathcal W}D(\mu_{j,\alpha},P(\alpha)),
\]
Lemma~\ref{lem:comparison} and \eqref{eq:select} give
\begin{equation}\label{eq:approx}
 \E E_j\le 5\rho+o(1),\qquad
 \E D(\mu_{A_j},P((1)))\le \rho+o(1).
\end{equation}
The second estimate uses one sampled site in the part of all children. The measurable \(E_j\) bounds every prescribed approximation error, by the truncation and rounding estimate. At \(B_j\) the reduced overlap has second moment at most \(1/h\), since all children are independent and their overlaps centered.

The functions \(q,v\) change by at most \(2e,4e\), respectively, when \(W_2\le e\). This follows from the Lipschitz bounds for \(x^2\) and \(|x|\) on \([-1,1]\), applied also to the square of the first absolute moment. Hence \(Q(A_j)\ge1-\eta\) for large \(j\), and \(Q(B_j)\to0\). By Markov's inequality \(\Prob(E_j>\eta^2/100)\le\eta\) for large \(j\). This proves part 1 of Theorem~\ref{th:finite}.

\subsection{Variance, triangle gap and intermediate values}

Under \(P(w^{(2)})\) the absolute overlap is fair on \(\{0,1\}\). Its variance is \(1/4\). The Lipschitz bound for \(v\) on \(E_j\le\eta^2/100\) gives the thermal assertion at label 2, and \eqref{eq:approx} gives the averaged one.

For \(P(w^{(3)})\) divide the last two signs of each replica by its first. The resulting points are independent and uniform on \(\{-1,1\}^2\). The absolute overlap is one minus half the Hamming distance of the two points. Three points are distinct with probability \(3/8\), and then the ordered absolute overlaps are \(0,1/2,1/2\). In a three-replica coupling with mean coordinate error \(e\), the expected maximum absolute error is at most \(3e\). Each order statistic changes by at most the maximum, hence the gap by at most twice that maximum. For \(e\le\eta^2/100\) the loss in probability at threshold \(1/2-\eta\) is at most \(6e/\eta<\eta\), proving part 2.

At labels 1 and 4, \(Q\) is within \(\eta/2\) of one and zero respectively for large \(j\), and \(V\) is within \(\eta/2\) of zero at both. At label 2, \(V\ge1/4-\eta/2\). These estimates follow from \eqref{eq:approx}. By Lemma~\ref{lem:comparison} the maximum change of either averaged functional in a single step tends to zero. For \(Q\) take the first step crossing the prescribed value from above, and for \(V\) take the first crossing from below between labels 1 and 2. These are deterministic choices and require no monotonicity. This proves part 4.

\section{Smoothness and the absence of absolute ties}\label{sec:density}

The small parts cost little in the approximation estimate. Their number at a suitable scale will control the Fourier transform in every direction. Write \(\mathcal G_j\) for the finite collection of labelled graphs and the segment from label 1 to label 4. For \(\mu\in\mathcal M\) let \(\widehat\mu_r\) be the characteristic function of its first \(r\) replicas' off-diagonal coordinates.

For a classical one-dimensional example of Fourier smoothing by independent signs, see Schmuland~\cite{Sch}. Here the estimates must hold in every direction and simultaneously along a sequence of changes to the graph.

\begin{proposition}[A bound at each fixed frequency]\label{prop:fourier}
For each \(r\ge2\) there exist constants \(C_r,a_r>0\), which may depend on the fixed accuracy \(\eta\), such that for every \(\xi\in\R^{d_r}\)
\begin{equation}\label{eq:fourier}
 \limsup_{j\to\infty}\E\max_{G\in\mathcal G_j}
       |\widehat{\mu_G}_r(\xi)|
 \le C_r\exp\left(-\frac{a_r|\xi|}{\log^2(2+|\xi|)}\right).
\end{equation}
\end{proposition}

\begin{proof}
In a small part \(P\) write \(\mathbf X_P\in[-1,1]^{d_r}\) for its vector of overlaps in the reduced law, each averaged over the full children of \(P\). At fixed bonds it has mean zero and covariance \(u_P I_{d_r}\). Indeed distinct pairs have a replica in their symmetric difference, and flipping this replica cancels their mixed moment. Replica permutation gives equal variances.

At scale \(m\) the weight is
\[
 z_m=\frac{\lfloor c2^{-m}h\rfloor}{h},
 \qquad (c/2)2^{-m}\le z_m\le c2^{-m}
\]
for all \(m\le j\) at large \(j\). Let \(\mathbf X'_P\) be an independent copy at the same bonds. For \(2\sqrt{d_r}z_m|\xi|\le1\) we have
\begin{align*}
 1-\left|\ang{\exp(\mathrm i z_m\xi\cdot\mathbf X_P)}\right|^2
 &=\ang{1-\cos(z_m\xi\cdot(\mathbf X_P-\mathbf X'_P))}\\
 &\ge z_m^2|\xi|^2 u_P/2,
\end{align*}
by \(1-\cos y\ge y^2/4\) for \(|y|\le1\). Thus the modulus is at most \(\exp(-z_m^2|\xi|^2u_P/4)\). The reduced overlap is a sum of the independent small-part vectors with these weights and an independent remainder. The product of the moduli for any one scale bounds the reduced characteristic function for every graph in \(\mathcal G_j\), regardless of the law on the distinguished set.

Let \(\mathcal B_m\) be the small parts at scale \(m\) with \(Q_P\ge1/2\). For \(m_0\le m\le j\) there are at least \(b_m/2\) by \eqref{eq:select}. Their \(u_P\)'s are independent over the bonds of the distinct reduced parts, take values in \([0,1]\) and have means at least \(1/2\). The bounded interval exponential estimate used for \eqref{eq:entropy} gives
\begin{equation}\label{eq:scaleevent}
 \Prob\left\{\sum_{P\in\mathcal B_m}u_P<b_m/8\right\}
 \le e^{-c_1 b_m}
\end{equation}
for an absolute \(c_1>0\), since the mean sum is at least \(b_m/4\).

For large \(|\xi|\) choose the least \(m\ge1\) with \(2\sqrt{d_r}c2^{-m}|\xi|\le1\). Then
\[
 z_m|\xi|\ge1/(8\sqrt{d_r}),\qquad
 b_m\ge c_r|\xi|/\log^2(2+|\xi|).
\]
For every sufficiently large \emph{fixed} frequency the scale lies in \([m_0,j]\) eventually. Off the exceptional event in \eqref{eq:scaleevent}, multiplication gives a bound \(\exp(-c'_r b_m)\) for all the reduced laws. On the event the modulus is at most one. For this fixed frequency the difference of characteristic functions is bounded by \(d_r|\xi|\) times the corresponding \(W_r\). Lemma~\ref{lem:comparison} therefore gives \eqref{eq:fourier}, increasing \(C_r\) to cover bounded frequencies.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:finite}]
Take any of the deterministic choices in part 3. For a weak subsequential limit of averaged laws, \eqref{eq:fourier} bounds the modulus of its characteristic function by taking the modulus after averaging. For a distributional limit \(\mu\) of the random laws, the map \(\nu\mapsto|\widehat\nu_r(\xi)|\) is bounded and continuous. Thus the same bound holds for \(\E|\widehat\mu_r(\xi)|\).

The right side of \eqref{eq:fourier} times any polynomial in \(|\xi|\) is integrable on \(\R^{d_r}\). Tonelli's theorem and a countable intersection over \(r\) and nonnegative integer powers give all the corresponding absolute integrability statements almost surely for the random limit. Fourier inversion gives \(C^\infty\) densities in both cases. Indeed, inserting a Gaussian cutoff gives the density after adding independent centered Gaussian noise. As its variance decreases to zero the inverse transforms converge with all derivatives by dominated convergence, and weak convergence identifies the law. Each density is supported in the coordinate cube. Integration over unused coordinates gives the assertion for all finite projections.

Equality of two distinct absolute overlaps lies in a union of two Lebesgue-null hyperplanes. For fixed \(r\) the union of all such tie events is closed. If its probabilities under the averaged laws failed to vanish, compactness and the closed-set inequality would give positive tie probability in a subsequential limit. This contradicts smoothness. The averaged probabilities are the disorder means of the thermal tie probabilities, proving part 3.
\end{proof}

\paragraph{A two-entry identity.}
For every limiting \emph{averaged} law along the designated choices of Theorem~\ref{th:finite}, part 3, the two-entry Ghirlanda--Guerra identity \cite[(28) with \(s=2\)]{GG} fails for the site overlap, its absolute value and its square. In fact let \(Y_{ab}\) be any one of these transforms and let \(\pi\) be the law of \(Y_{12}\). The identity would give
\begin{equation}\label{eq:gg}
 \operatorname{Law}(Y_{12},Y_{13})
 =\tfrac12\pi\otimes\pi+\tfrac12\operatorname{Law}(Y_{12},Y_{12}).
\end{equation}
The left side gives zero mass to equality. The right side gives it \(1/2\) since \(\pi\) has no atoms. Decreasing continuous approximations to the diagonal indicator also separate the laws. The completed endpoint \(B_j\) has the zero-array limit, which satisfies \eqref{eq:gg}. This calculation tests only the specified site observables.

\section{Many limits on one exhaustion}\label{sec:exhaust}

\begin{proof}[Proof of Theorem~\ref{th:exhaust}]
Use the finite construction at the specified \(\eta,\beta\), with any diverging allowance. We first isolate events that will allow choices of subsequences after observing the disorder.

\paragraph{Successful stages.}
At stage \(j\) require \(E_j\le\eta^2/100\) from Section~\ref{sec:selection}. Also require that \(q(\mu_{B_j})\), the maximum comparison error from Lemma~\ref{lem:comparison} for the comparisons used here, and the maximum \(D\) jump on the segment are at most \(\epsilon_j\). We can choose deterministic \(\epsilon_j\downarrow0\) sufficiently slowly that the latter three bounds hold together with probability tending to one, by convergence in probability. Finally choose \(m_1\ge m_0\) with \(\sum_{m\ge m_1}e^{-c_1 b_m}\le1/8\), and require
\[
 \sum_{P\in\mathcal B_m}u_P\ge b_m/8\qquad (m_1\le m\le j).
\]
By \eqref{eq:approx} and \eqref{eq:scaleevent}, the intersection of these requirements has probability at least \(1/2\) for every sufficiently large \(j\).

Along any sequence of successful stages, every weak limit of laws chosen from \(\mathcal G_j\) is smooth, even for choices depending on the bonds. Indeed, for each \(r\) and every sufficiently large fixed \(|\xi|\), its scale in the proof of Proposition~\ref{prop:fourier} lies in \([m_1,j]\) eventually. The product bound then holds at the realized bonds for all the reduced laws under consideration. The comparison error at \(\xi\) is at most \(d_r|\xi|\epsilon_j\). Passing to any weak limit gives the same integrable decay with polynomial weights as before. The argument is deterministic on the success events.

\paragraph{A single attachment.}
For \(n'=|A_j|\) let \(r_0=\lfloor(n')^{1/4}\rfloor\). There is a site of \(A_j\) maximizing the first coordinate in \(B_j\). Otherwise an added maximizer would have at most one neighbor in \(A_j\), since only one neighboring site has strictly smaller first coordinate. From such an old site extend a straight path of length \(r_0\) in the positive first direction. Make its endpoint the center of the nearest face of a solid lattice cube of side \(2r_0+1\) extending farther in that direction. For large \(j\) the only edge from the old graph to this attachment is the first path edge, by maximality and the separation of the cube. Use the same attachment for every intermediate set at this stage, then translate the cube center to the origin.

The extra \(O(r_0^3)=o(n')\) sites fit with the old graph in a cube of side \(O((n')^{1/3})\). At fixed bonds, summing over all added spins gives a constant in the attaching spin by spin flip. Thus the old marginal is unchanged, and the overlap law changes by \(o(1)\) in \(D\) uniformly by the volume bound. A deletion budget of the augmented size to the power \(\kappa\) is at most \(2|B_j|^\kappa\) for large \(j\). Section~\ref{sec:survival} still gives a component containing a \(1-o(1)\) fraction, even ignoring the attachment. All but a vanishing fraction of the sites have degree at most three. In particular a positive fraction of sites have missing neighbors in \(\Z^3\), so these sets are non-F{\o}lner. We impose neither the degree-three bound nor the bounded-hole condition of Theorem~\ref{th:finite} on the exhaustion.

\paragraph{An increasing sequence.}
Thin the stages deterministically so that each new solid cube contains the preceding augmented \(B_j\) strictly in its interior. The old graphs before attachment are then disjoint across stages. Success depends only on their own bonds, so these events are independent in one lattice disorder. The attachments may overlap earlier graphs without changing this independence.

At each stage start with the augmented \(A_j\) and end with the augmented \(B_j\). Use a deterministic cycle of stage types. One type visits the entire augmented segment from label 1 to label 4 between the endpoints. There is one further type for each label, visiting that augmented graph between the endpoints. Within every stage the sets increase by inclusion. Omit repetitions. The growing centered cubes ensure exhaustion. By independence and the uniform positive success probability, almost surely each type succeeds infinitely often.

On successful completed endpoints \(q\to0\), including the vanishing attachment error. By replica exchangeability each entry then has second moment tending to zero. Thus the zero-array law is a subsequential limit. For each label, extract a convergent subsequence of its successful visits by compactness. The limit is smooth by the successful-stage bound. For every \(w\) assigned to that label, lower semicontinuity of \(D\) preserves the error \(\eta^2/100\). Only finitely many subsequences are needed for all \(w\).

\paragraph{Connectedness.}
At each successful stage of the segment type take the nonempty finite set \(K_j\) of quenched laws on that augmented segment. Extract a Hausdorff limit \(K\) in the metric \(d_0\). For completeness, the functions \(d_0(\cdot,K_j)\) are uniformly bounded and 1-Lipschitz on the compact space \(\mathcal M\). A subsequence converges on a countable dense set and hence uniformly. The limiting function has a nonempty compact zero set \(K\), by taking a limit of points in the \(K_j\). Uniform convergence puts every point of \(K\) within \(o(1)\) of \(K_j\). Conversely any points of \(K_j\) staying a positive distance from \(K\) would have a limit point where the limiting function vanishes. This proves Hausdorff convergence.

Each point of \(K\) is a weak subsequential limit along the exhaustion and is smooth. The maximum successive jump tends to zero in \(d_0\), since \(d_0\le D\) and the attachment errors vanish. If \(K\) split into two nonempty disjoint compact pieces, their distance would be positive. For large \(j\) the segment would visit small separated neighborhoods of both pieces and stay in their union, forcing a jump bounded away from zero. Thus \(K\) is connected.

Extract further so the four special laws converge. Their limits belong to \(K\) and retain the four \(D\) bounds by lower semicontinuity. Hence \(q\) takes a value below \(\eta\) and another above \(1-\eta\), and \(v\) takes a value below \(\eta\) and another above \(1/4-\eta\). The continuous images \(q(K)\) and \(v(K)\) are intervals. The third label gives the gap bound by the same three-replica coupling as in Section~\ref{sec:selection}. Finally each smooth law gives probability zero to any absolute tie on any fixed triple, hence also to the countable union over triples.
\end{proof}

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.

\end{document}